\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in,headheight=16pt]{geometry}
\IfFileExists{glyphtounicode.tex}{\input{glyphtounicode}\pdfgentounicode=1}{}
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor,fancyhdr}
\definecolor{pine}{RGB}{10,89,84}
\usepackage[colorlinks,allcolors=pine,pdftitle={A proof of Babai's conjecture on automorphism groups of Steiner designs},pdfauthor={Jeffery Kline}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\calT}{\mathcal T}
\newcommand{\la}{\lambda}
\newcommand{\e}{\mathbf e}
\newcommand{\Z}{\mathbb Z}
\newcommand{\inv}{^{-1}}
\newcommand{\pt}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A proof of Babai's conjecture\\on automorphism groups of Steiner designs\par}
\vspace{10pt}
{\large Jeffery Kline\par}
\vspace{4pt}
{\small January 1, 2027\\[3pt]Version 1.0.0\quad\href{https://doi.org/10.5281/zenodo.25871806}{doi:10.5281/zenodo.25871806}\\[2pt]First public release and DOI: January 1, 2027 (UTC)\par}
\end{center}
\vspace{6pt}
\begin{abstract}
A Steiner design with block size $k$ is a set of points with a family of $k$-point blocks such that every two points lie together in exactly one block. We prove that for every $k\ge3$ and every finite group $G$ there are infinitely many $v$ for which some Steiner design with $v$ points and block size $k$ has full automorphism group isomorphic to $G$. This proves Conjecture 2.8 of Babai (1981), which asks for one such design for each $k$ and $G$, in the stronger form stated by Kantor. It was previously known for $k=3$ and when $k$ or $k-1$ is a prime power.

At each order $v$ that we construct there are at least $\exp(cv^2)$ nonisomorphic designs with this property, where $c>0$ depends only on $k$ and $G$. The proof uses a decomposition theorem of Keevash to build designs on which $G$ acts, and then changes local coordinates at random to rule out every other automorphism. It gives no explicit orders. The derivation of both results from the form of Keevash's theorem that we use is formalized in Lean 4.
\end{abstract}

\section{Introduction}\label{sec:intro}

A Steiner $2$-$(v,k,1)$ design is a set of $v$ points with a family of $k$-element subsets, called blocks, such that every pair of distinct points lies in exactly one block. An automorphism is a permutation of the points that carries blocks to blocks. We ask which finite groups are isomorphic to the \emph{full} automorphism group of a design with a given block size.

The word \emph{full} carries the difficulty. It is one task to build a design on which $G$ acts, and another to be sure that nothing else does. Frucht~\cite{frucht} proved in 1939 that every finite group is the full automorphism group of a graph, and many kinds of combinatorial object have since been shown to have the same property. Babai surveyed the subject in 1981. His Conjecture~2.8 \cite[p.~8]{babai} says that for every fixed $k\ge3$ every finite group is the full automorphism group of some Steiner $2$-$(v,k,1)$ design. Kantor~\cite[Section~1]{K2} states it in a stronger form, with infinitely many orders $v$ for each group. We prove the stronger form.

Several cases were known. For triples, Mendelsohn~\cite{mendelsohn} showed in 1978 that every finite group occurs, and Doyen and Kantor~\cite{DK} that it occurs at every sufficiently large order $v\equiv1,3\pmod6$. When $k$ or $k-1$ is a prime power, Babai~\cite[p.~8]{babai} announced that every finite group occurs, without publishing a proof. Kantor~\cite{K1} proved it, with infinitely many $v$ for each group. Kantor starts from the lines of a projective or affine space over a finite field, changes them in a few subspaces, and recovers the space from the resulting design. For other block sizes, he wrote that the conjecture ``presently seems out of reach''~\cite[Section~1]{K2}, because no method was apparent for recovering a geometry from the design. The smallest $k$ for which neither $k$ nor $k-1$ is a prime power is $15$. We prove the conjecture for every $k\ge3$.

\begin{theorem}\label{main}
For every integer \(k\ge3\) and every finite group \(G\), there are
infinitely many orders \(v\) for which a Steiner \(2\)-\((v,k,1)\)
design has full automorphism group isomorphic to \(G\).
More precisely, there exist fixed integers \(f,h,L\), each at least
\(k\), for which this holds at \(v=f+mh\) for every sufficiently large
\(m\equiv1\pmod{L(L-1)}\). The action can be chosen to fix a subdesign
of order \(f\) pointwise and to act freely on its complement.
\end{theorem}

The designs are also numerous: at each of these orders, once $m$ is large enough, there are at least $\exp(cv^2)$ of them up to isomorphism, for some $c>0$ that depends only on $k$ and $G$ (Corollary~\ref{count}). The theorem does not say how large $m$ must be, and it does not reach every admissible order. For triples the theorem of Doyen and Kantor is stronger in that respect.

\subsection*{How the proof goes}

Existence and rigidity are handled separately.

\emph{Existence.} Take many fibres indexed by $i$, each a copy of a finite group $P$. We want to cover every pair of points in different fibres exactly once, except for the pairs in certain omitted matchings. Each omitted matching joins $(i,x)$ to $(j,xd)$ for all $x\in P$, with $i,j,d$ fixed, and each fibre has boundedly many partners with which a matching is omitted. Section~\ref{sec:tags} does this by blocks on which $P$ acts, provided that $P$ is perfect, that there are enough fibres, and that two divisibility conditions hold. For a general group the labels $d$ give a further obstruction, a homomorphism from $P$ to an abelian group. For a perfect group every such homomorphism is trivial. The completion is an application of Keevash's theorem on decompositions~\cite{Kee}, the one deep result we use. The labelled blocks of Section~\ref{sec:tags} are, up to inverting the labels, the signed blocks of Kline~\cite{Kline}, where this kind of obstruction is described for every finite group. We embed $G$ in an alternating group to have a perfect group to work with. Section~\ref{sec:seed} then builds a \emph{seed}: a design on a fixed set $F$ together with a finite perfect group $H$ containing $G$, on which $G$ acts by fixing $F$ and multiplying in $H$.

\emph{Assembly.} Take many copies of the seed that share the set $F$. Each copy contributes a \emph{cluster} of $|H|$ points, and only the pairs of points in different clusters remain to be covered. An ordinary Steiner design whose points are the clusters, and whose blocks have some larger size $L$, says which sets of $L$ clusters to fill together. For each such set we use one pattern, built in Lemma~\ref{path}. The only symmetries of the pattern that preserve every cluster are the simultaneous left multiplications by elements of $H$. In each copy of the pattern we change the coordinates of every cluster independently and at random, by permutations that commute with $G$. So $G$ still acts.

\emph{Rigidity.} Fix a permutation $\sigma$ of the points that does not come from $G$. There are three cases.
\begin{itemize}
\item If there are many clusters that $\sigma$ does not preserve, then for it to be an automorphism a number of events proportional to $v^2$ must all occur. After some of the random choices are revealed these events are independent, and the probability of each is at most a constant less than one.
\item If $\sigma$ preserves most clusters but on many of them does not act as an element of $G$, the same holds with a different family of events.
\item In the remaining case $\sigma$ cannot be an automorphism. If it were, it would agree with one element of $G$ on more points than two distinct automorphisms can share.
\end{itemize}
So each such $\sigma$ is an automorphism with probability at most $\exp(-\eta v^2)$ for a fixed $\eta>0$. There are at most $v!$ permutations, far fewer than $\exp(\eta v^2)$, so some choice of coordinates leaves no automorphisms except those in $G$. The argument does not assume that the clusters can be recognized from the design.

\section{Completing labelled pairs}\label{sec:tags}

For a finite group \(P\) and distinct indices \(i,j\), a tag is a symbol
\([i,j;d]\) with \(d\in P\), subject to the identification
\([i,j;d]=[j,i;d\inv]\). Write \(K=\binom{k}{2}\). A labelled clique
on a \(k\)-set \(S\) consists of the \(K\) tags
\([i,j;a_i\inv a_j]\) given by labels \(a_i\in P\) for \(i\in S\).
Simultaneous left multiplication leaves the tags unchanged. On the
fibres \(\{i\}\times P\), the tag \([i,j;d]\) represents the matching
\[
 \big\{\{(i,x),(j,xd)\}:x\in P\big\}.
\]
Thus developing a labelled clique into the blocks
\(\{(i,xa_i):i\in S\}\), one for each \(x\in P\), covers its matchings
exactly once. This is the group development used in signed designs.

\begin{lemma}\label{dense}
Fix \(k\ge3\), a finite perfect group \(P\), and a constant \(\Delta\).
On \(n\) indices start with all tags and delete any subset supported on
the edges of a graph of maximum degree at most \(\Delta\). Let \(J\) be
the remaining set. Suppose \(k-1\) divides the number of tags incident
with each index and \(K\) divides \(|J|\). For all sufficiently large
\(n\) the set \(J\) partitions into labelled cliques.
\end{lemma}

\begin{proof}
We verify the hypotheses of Keevash~\cite[Theorem 3.1]{Kee}, using
the numbering of version 1. In that theorem an elementary system on
an adapted complex admits an exact decomposition if the target belongs
to the integral decomposition lattice, is regular with the stipulated
positive weights, and satisfies the extension condition for every
pattern. We describe the vector encoding to make the lattice and the
regularity conditions unambiguous.

\pt{Complex and patterns}
Take \(q=k\), \(r=2\), \(D=p=|P|\), \(\Sigma=S_k\), and let
\(\Phi_B\) be all injections \(B\to[n]\) for each \(B\subseteq[k]\).
Restriction and precomposition show that \(\Phi\) is a
\(\Sigma\)-adapted complex. For each \(a\in P^k\) with \(a_1=1\) take a
separate copy \(A^a\) of \(\Sigma^{\le}\), with its vertices indexed by
\([k]\). For \(B=\{s,t\}\), \(s<t\), and an injection
\(\theta:B\to V(A^a)\), define
\[
 \gamma^a_\theta=\e_{a_{\theta(s)}\inv a_{\theta(t)}}\in\Z^P ,
 \qquad
 J_\psi=\sum_{d:\,[\psi(s),\psi(t);d]\in J}\e_d
 \quad(\psi\in\Phi_B),
\]
where \(\e_d\) is the \(d\)-th unit vector. We also write \(J\) for
this vector system. A full embedding is an injection of the pattern's
\(k\) vertices into \([n]\). Its molecule records the tags of precisely
one labelled clique in all the coordinate slots of the complex.

\pt{Atoms and types}
The orbit of \(\psi\) consists of all two-slot injections with the same
unordered image. The restriction of a molecule to such an orbit, when
nonzero, records a single tag. It has a unit vector at the label in
each forward slot and at the inverse label in each reverse slot.
Different tags have disjoint coordinate supports, including when their
labels are mutually inverse but unequal. Hence the distinct atoms are
linearly independent, as required by Definition~2.22 of~\cite{Kee}.
For a fixed \(B\) the type of \(\theta\) is determined by the directed
label and determines it, since reindexing either preserves or reverses
the direction. Thus every nonzero type coefficient at \(\psi\) is
exactly its tag indicator, by Definitions~2.26 and~2.36. A permitted
embedding uses only retained tags.

\pt{Integral lattice}
Use the free abelian group on \emph{all} tags, identified with their
atom span. Pass to its quotient by the subgroup generated by all
labelled cliques in the full complex. This is the lattice test in
Theorem~3.1 of~\cite{Kee}. The support restriction on embeddings enters
the regularity test below.

Fix \(i,j\) and a \(k\)-set containing them. Let
\(F(d)=[i,j;d]-[i,j;1]\) in the quotient. Give \(i,j\) the labels
\(x,y\) and all other vertices the identity. Subtract the two clique
relations with just one of \(x,y\) replaced by \(1\), then add the
all-identity relation. Only the pair \(i,j\) contributes, giving
\[
 F(x\inv y)=F(x\inv)+F(y).
\]
Every label assignment used here can be normalized by left multiplication.
Thus \(F\) is a homomorphism into an abelian group and vanishes by
perfectness. Write \(E_{ij}=E_{ji}\) for the common class of the tags
on this pair.

For a \((k-1)\)-set \(S\) disjoint from \(i,j\), subtract two clique
relations to get \(\sum_{\ell\in S}(E_{i\ell}-E_{j\ell})=0\).
When \(n\ge k+2\), exchanging one member of \(S\) shows that
\(E_{i\ell}-E_{j\ell}\) is independent of \(\ell\notin\{i,j\}\).
Call it \(d_{ij}\). Then \((k-1)d_{ij}=0\). Evaluating on a common
outside vertex gives \(d_{ij}+d_{jt}=d_{it}\) for distinct \(i,j,t\).
Put \(u_1=0\) and \(u_i=d_{i1}\) otherwise. The quantity
\(E_{ij}-u_i-u_j\) is independent of \(i\) for fixed \(j\), hence
constant by symmetry. Denote it by \(W\). A clique relation now gives
\(KW=0\), since \((k-1)u_i=0\). The class of \(J\) is
\[
 |J|W+\sum_i \deg_J(i)u_i=0.
\]
This proves the required lattice membership over the integers. It is
the only use of perfectness. The remaining checks hold for every finite
group \(P\).

\pt{Regularity}
Fix a retained tag and one slot \(\psi\) for its pair. Before deletions,
the number of pattern embeddings contributing its type at \(\psi\) is
\[
 M=k!\binom{n-2}{k-2}p^{k-2}.
\]
For each support there are \(k!\) vertex orders. Fixing the quotient
of two labels leaves \(p^{k-2}\) assignments after normalization.
Any lost embedding uses a damaged pair \emph{other than} the specified
pair. With one endpoint fixed there are at most \(\Delta\) choices for
its damaged neighbour. With neither fixed there are at most \(n\Delta\)
ordered damaged pairs. Consequently only \(O(n^{k-3})\) embeddings are
lost, uniformly, with the second case absent for \(k=3\).
Give every permitted embedding weight \(1/M\). Each retained type
receives \(1+O(1/n)\) and each missing type receives zero. Since
\(1/M=\Theta(n^{2-k})\), these weights satisfy Definition~2.37 of
\cite{Kee} with any sufficiently small fixed \(\omega>0\) and any
fixed positive error tolerance allowed by the theorem, for large \(n\).

\pt{Extendability and parameters}
For a pattern \(A^a\), the extra system \(\gamma[J]^{A^a}\) of
Definition~2.25 tests the prescribed tag on a pair. In an extension
of the fixed rank required by the theorem, each extra pair constraint
contains a free vertex by Definition~2.10. With \(w\ge1\) free vertices
we may avoid every damaged pair on these constraints. Collisions and
damaged pairs exclude \(O(n^{w-1})\) of the \(n^w\) assignments,
uniformly in the fixed images, by the same degree bound. The number
of constraints is bounded in terms of the rank and \(k\). When \(w=0\)
there is the given embedding and no extra constraint. This proves
extendability for every pattern.

In the notation of Theorem~3.1 take rank \(h_* = 2^{50k^3}\)
and exponent \(\delta=2^{-10^3k^5}\). Choose a fixed
\(0<\omega<\min(1/2,\omega_0)\) small enough for the weight bounds,
then a fixed tolerance \(0<c_*\le\omega^{h_*^{20}}\).
Finally take \(n\) large enough for all bounds, including
\(n^{-\delta}<\omega\). The theorem gives a decomposition of \(J\).
The atom interpretation converts it into the claimed partition.
\end{proof}

In particular, taking \(P\) trivial and deleting nothing gives an
ordinary Steiner \(2\)-\((n,k,1)\) design for every sufficiently large
\(n\equiv1\pmod{k(k-1)}\). We will use this observation twice, with
different fixed block sizes.

\section{A seed with a fixed subdesign}\label{sec:seed}

We first record a device for prescribing a sparse family of cliques.
All constants in it are independent of the number of indices.

\begin{lemma}\label{helpers}
On \(n\) indices let a graph of bounded maximum degree specify forbidden
pairs. Suppose there are \(O(n)\) requests, each starting with one or
two distinct indices, and each index occurs in a bounded number of
starts. For each request we can add a prescribed bounded number of new
indices, distinct within the request, so that every pair involving an
added index in that request is allowed and is used as such a pair only
once. The graph of all these new pairs has bounded maximum degree,
provided \(n\) is sufficiently large.
\end{lemma}
\begin{proof}
Bound the total number of additions by \(An\). Limit each index to
\(\lceil 2A\rceil+1\) uses as an added index, so fewer than half have
reached the limit at any step. Mark all forbidden pairs initially.
Complete one request at a time. For each addition avoid the current
indices and all their marked neighbours, and mark the new pairs at once.
The marked degree stays bounded since each index has boundedly many
uses of either kind and request sizes are bounded. This excludes only
\(O(1)\) more choices at each step.
\end{proof}

\begin{lemma}\label{seed}
There exist a finite perfect group \(H\) containing \(G\), with
\(h=|H|>k\) and \([H:G]\ge3\), and a Steiner \(2\)-\((f+h,k,1)\)
design on \(F\sqcup H\) with \(|F|=f\). The set \(F\) carries a
subdesign, and \(G\) acts by automorphisms fixing \(F\) pointwise
and acting by left multiplication on \(H\).
\end{lemma}

\begin{proof}
Embed \(G\) in an alternating group \(\Gamma=A_a\), \(a\ge5\), by
taking two copies of its regular action and adding fixed letters if
necessary. The group \(\Gamma\) is perfect. Put \(g=|\Gamma|\), let
\(z\) be its number of involutions, and put \(t=(g-1-z)/2\).
Choose \(f\ge z\), congruent to \(1\) modulo \(k(k-1)\), large enough
for a Steiner design of block size \(k\) on a set \(F\) of size \(f\).
Fix that design. If \(k\) is odd, reserve a different \(p_s\in F\)
for each involution \(s\). Let \(u=f-z\) in this case and \(u=f\)
if \(k\) is even. Put \(d=\lfloor k/2\rfloor\).

Use \(b\) fibres \(\{i\}\times\Gamma\), where \(b=|A_j|=j!/2\)
for sufficiently large \(j\). We may require both \(k(k-1)\) and
\(d^z(k-1)^u\) to divide \(b\). Keep the design on \(F\). Develop
each of the following blocks by left multiplication in \(\Gamma\),
fixing \(F\), always taking distinct translates only.

\pt{Partitions}
For each involution take a partition of the indices into \(d\)-sets.
For each of the \(u\) unreserved points take a partition into
\((k-1)\)-sets. Choose these partitions so that two distinct indices
occur together at most once across them all. Indeed, identify the
indices with
\[
 [d]^z\times[k-1]^u\times[b/(d^z(k-1)^u)]
\]
and vary one assigned coordinate at a time, holding all others fixed.
Coordinates of size one cause no pair to be used.

\pt{Involutions}
For an involution \(s\) and one part \(I\) of its partition, take
\[
 \bigcup_{i\in I}\{(i,1),(i,s)\},
 \qquad\text{adjoining }p_s\text{ if }k\text{ is odd}.
\]
The stabilizer is \(\{1,s\}\). The \(g/2\) translates correspond to
the sets \(\{x,xs\}\) partitioning \(\Gamma\). Within each fibre in
\(I\) they cover the pairs of difference \(s\) exactly once. Between
two fibres in \(I\) they use precisely the matchings with tags \(1,s\),
each once. If present, \(p_s\) is joined once to each point of the
fibres in \(I\).

\pt{Unreserved points}
For each unreserved point \(p\) and part \(I\) of its partition take
\(\{p\}\cup\{(i,1):i\in I\}\). Its \(g\) translates join \(p\) to all
points of these fibres once and use just tag \(1\) on each pair of
indices in \(I\). All pairs meeting \(F\) are now covered.

\pt{Other differences}
Choose a representative \(x\) of each of the \(t\) inverse pairs of
nonidentity elements of order greater than two. For each such \(x\)
and each \(i\), take
\[
 \{(i,1),(i,x)\}\ \cup\ \{(\ell,1):\ell\in I_{i,x}\}.
\]
Use Lemma~\ref{helpers} with start \(i\) and \(k-2\) additions to
choose \(I_{i,x}\), initially forbidding every pair used by the
partitions. Their maximum degree is at most \(z(d-1)+u(k-2)\).
Since \(x^2\ne1\), the \(g\) translates cover the distinct unordered
pairs of this inverse class within fibre \(i\) exactly once. They use
tags \(1,x\inv\) from \(i\) to each added index and tag \(1\) between
added indices. These matchings do not overlap any earlier ones.

\pt{Completion}
All uncovered pairs are now whole matchings between distinct fibres,
with deletions supported on a graph of bounded degree. Each remaining
tag incident with \(i\) contributes one uncovered neighbour at each
point of fibre \(i\). Thus the remaining tag degree is divisible by
\(k-1\), since \(gb+f-1\) is, and each block through a point accounts
for \(k-1\) neighbours. The number of remaining tags is
\[
 g\binom b2-zb(d-1)-\frac{ub(k-2)}2-tb(K-1).
\]
Indeed, an involution part uses \(2\binom d2\) tags, an unreserved
part uses \(\binom{k-1}2\), and the last kind of block uses \(K-1\).
The displayed number is divisible by \(K\) since \(2K\mid b\).
Lemma~\ref{dense} for \(P=\Gamma\) completes the design by developing
the resulting labelled cliques. Its threshold is independent of \(j\).

Identify the moving points with \(H=\Gamma\times A_j\), using \(A_j\)
to index the fibres. This group is perfect and contains \(G\) in the
first factor. Taking \(j\) sufficiently large gives both size conditions.
Only the first factor needs to act on the seed.
\end{proof}

\section{A transversal filling with controlled symmetries}

Write \(\la_a(x)=ax\) on \(H\). A transversal filling of \(L\) clusters
\(X_i=\{i\}\times H\) consists of \(k\)-sets meeting each cluster at
most once and covering each pair from distinct clusters exactly once.
The support of a block is the set of indices it meets.

\begin{lemma}\label{path}
For every sufficiently large \(L\equiv1\pmod{k(k-1)}\), there is a
transversal filling \(\mathcal D_0\) whose automorphisms preserving
each cluster setwise are precisely the simultaneous left translations
\((\la_a,\ldots,\la_a)\), \(a\in H\).
\end{lemma}
\begin{proof}
Start with all \(H\)-tags on \([L]\). For each edge \(i,i+1\) of
the path \(1,\ldots,L\), and each \(d\in H\), prescribe a clique with
labels \(1,d\) on these two indices and \(1\) on \(k-2\) added indices.
In Lemma~\ref{helpers} forbid the path edges and use the two endpoints
as the start. There are \(h(L-1)\) requests, with each index in at
most \(2h\) starts. Every pair except the starting pair in each
request is fresh and off the path. Starting pairs use distinct tags.
Thus no tag is used twice, the graph of used pairs has bounded degree,
and the prescribed supports are distinct since \(k\ge3\).

The initial tag degrees \(h(L-1)\) and total \(h\binom L2\) satisfy
the divisibilities of Lemma~\ref{dense}. Removing whole cliques
preserves both conditions. Apply that lemma with \(P=H\) and develop
all the cliques, prescribed and new. No new clique uses a path edge
because all its tags have been used. Consequently on each prescribed
support there is exactly one developed orbit of blocks.

A permutation preserving each cluster and the filling preserves each
support class of blocks. In particular, projecting the blocks of a
prescribed support to the two path endpoints recovers their matching.
Writing the cluster permutations as \(\tau_i\), we obtain
\[
 \tau_{i+1}(xd)=\tau_i(x)d \qquad(x,d\in H,\ 1\le i<L).
\]
First set \(d=1\) to see that all the permutations agree. Then set
\(x=1\) to see that their common value is a left translation.
All simultaneous left translations preserve the filling by development.
\end{proof}

Let \(C\) be the centralizer of \(\la(G)\) in \(\Sym(H)\).
It consists of all \(G\)-equivariant permutations of \(H\). It is
transitive, since it contains all right translations. Moreover
\begin{equation}\label{eq:central}
 C_{\Sym(H)}(C)=\la(G).
\end{equation}
Indeed, the stabilizer \(C_x\) fixes \(Gx\) pointwise. Each point
outside \(Gx\) can be moved by a \(G\)-equivariant swap of two other
free orbits since \([H:G]\ge3\). A permutation commuting with \(C\)
therefore sends \(x\) to \(gx\) for some \(g\in G\). It agrees with
\(\la_g\) everywhere by transitivity. The reverse inclusion follows
from the definition of \(C\).

\section{Excluding additional automorphisms}\label{sec:rigid}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix the seed of Lemma~\ref{seed}, then \(L\) and a filling as in
Lemma~\ref{path}. Only \(m\) will grow. By Lemma~\ref{dense} with
trivial group and block size \(L\), for every sufficiently large
\(m\equiv1\pmod{L(L-1)}\) there is a Steiner \(2\)-\((m,L,1)\)
design on \([m]\). Write \(\calT\) for its block set and
\(r=(m-1)/(L-1)\) for its replication number.

\pt{Independent choices}
Use the point set
\[
 V=F\sqcup\bigsqcup_{i=1}^m X_i,\qquad X_i=\{i\}\times H.
\]
On each \(F\sqcup X_i\) put a copy of the seed, identifying the
subdesign on \(F\) in all copies and including its blocks only once.
Every seed block outside that subdesign meets \(F\) at most once.
For \(T\in\calT\), identify its indices in a fixed order with \([L]\)
and put a copy of \(\mathcal D_0\) on \(X_T=\bigcup_{i\in T}X_i\).
Change coordinates in this copy by applying an independent uniform
\(\phi_{T,i}\in C\) on each \(X_i\), \(i\in T\). All incidences
\((T,i)\) have independent choices, even when two blocks share \(i\).

Each pair within one cluster or meeting \(F\) has its unique seed
block. Each pair between different clusters has its unique block in
the filling on the unique \(T\) containing their indices. This gives
a Steiner design \(\mathcal D\), and the prescribed copy of \(G\)
acts on it, since the coordinate changes commute with \(\la(G)\).

Fix a permutation \(\sigma\) of \(V\). Call \(i\) displaced if
\(\sigma(X_i)\ne X_i\), and let \(u\) count such indices. On the
remaining clusters let \(\tau_i\) be the restriction of \(\sigma\)
in \(H\)-coordinates. Call \(i\) exceptional if
\(\tau_i\notin\la(G)\), and let \(s\) count these exceptional indices.
Call all other nondisplaced indices ordinary. Set
\(\varepsilon=1/(10L)\).

\pt{Many displaced indices}
Call \(T\) bad if some two points in distinct clusters of \(T\)
have images that do not lie in two distinct clusters of \(T\).
If \(T\) is not bad then \(\sigma(X_T)=X_T\), since each point of
\(X_T\) can be tested against a point of a different cluster there.
A displaced \(i\) belongs to at most one such \(T\), as two of these
unions would intersect in exactly \(X_i\). The number \(N\) of bad
members of \(\calT\) consequently satisfies
\[
 NL\ge u(r-1).
\]

For each bad \(T\) choose a witnessing pair \(x_T,y_T\) before
exposing any random choices. The block through their images is
either a deterministic seed block or belongs to a filling on some
\(T'\ne T\) determined by the two image points. In the latter case
draw an arrow from \(T\) to \(T'\) if \(T'\) is also bad. Every
induced subgraph of the underlying simple graph has at most as many
edges as vertices, by the outdegree bound of one. Successively
removing a vertex of degree at most two and colouring in reverse
order gives a three-colouring. Choose an independent class
\(\mathcal I\) of size at least \(N/3\).

Condition on all coordinate changes outside \(\mathcal I\). For each
\(T\in\mathcal I\) the target block through \(\sigma x_T,\sigma y_T\)
is now fixed. Expose the two coordinate changes on the clusters of
\(x_T,y_T\). This determines the block of the original template
through their preimages and hence a third cluster met by this block,
chosen in the fixed order. Such a cluster exists because \(k\ge3\).
Its coordinate change is still independent and uniform in \(C\).
By transitivity the resulting third point is uniform on its \(h\)
possible values. Its image under the fixed permutation \(\sigma\)
must lie in the target block, an event of probability at most \(k/h\).
The tests use disjoint sets of still random incidences for different
\(T\in\mathcal I\). Thus
\begin{equation}\label{eq:bad}
 \Pr(\sigma\in\Aut\mathcal D)\le (k/h)^{u(r-1)/(3L)}.
\end{equation}
For \(u\ge\varepsilon m\) this is \(\exp(-\Omega(m^2))\).

\pt{Many exceptional restrictions}
Suppose \(u<\varepsilon m\) and \(s\ge\varepsilon m\).
Each exceptional index lies in at least \(r-u\) members of \(\calT\)
with no displaced index, since any one other index excludes at most
one member through it. Hence there are at least \(s(r-u)/L\) such
members containing an exceptional index.

For any one of them, \(T\), an automorphism \(\sigma\) must preserve
its filling. Indeed, each block in that filling is determined by two
of its points in different clusters, and their images stay in those
clusters. Lemma~\ref{path} forces
\begin{equation}\label{eq:conj}
 \phi_{T,i}\inv\tau_i\phi_{T,i}=\la_a\qquad(i\in T)
\end{equation}
for a common \(a\in H\). Choose one exceptional \(j\in T\).
Expose the coordinate change at any other index of \(T\).
This determines the required common permutation. The conjugate at
\(j\) is uniform on its \(C\)-conjugacy orbit, of size at least two
by~\eqref{eq:central}. The probability of agreement is at most
\(1/2\). These tests are independent over \(T\). It follows that
\[
 \Pr(\sigma\in\Aut\mathcal D)\le 2^{-s(r-u)/L}
     =\exp(-\Omega(m^2)).
\]

\pt{Few indices of either kind}
Now suppose \(u,s<\varepsilon m\) and \(\sigma\in\Aut\mathcal D\).
Join ordinary indices if they lie together in an entirely ordinary
\(T\). For each ordinary index at most \(u+s\) incident members of
\(\calT\) are lost. Its degree is therefore at least
\[
 m-1-(L-1)(u+s)>m/2
\]
for large \(m\). The graph is connected. On each entirely ordinary
\(T\), the coordinate changes commute with all the \(\tau_i\), so
\eqref{eq:conj} forces equality of the restrictions. Thus \(\sigma\)
agrees with one \(g\in G\) on at least \((m-u-s)h\) points.

For any nonidentity automorphism \(\pi\) of a Steiner
\(2\)-\((v,k,1)\) design, choose a moved point \(x\).
A block through \(x\) with two fixed points is preserved setwise
and must contain \(\pi x\). Only one such block is possible, and
it has at most \(k-2\) fixed points. All other blocks through \(x\)
have at most one each. Hence
\[
 |\operatorname{Fix}(\pi)|\le (v-1)/(k-1)+k-3 .
\]
With \(v=f+mh\) this is less than \((m-u-s)h\) for large \(m\).
Applying the bound to \(g\inv\sigma\) if nonidentity shows
\(\sigma=g\). This argument also rules out a permutation acting
nontrivially only on \(F\).

\pt{Conclusion}
The first two probability bounds are uniform in \(\sigma\) in their
respective ranges, since \(h>k\) and \(L\) is fixed. The third range
allows no extra automorphism. For some \(\eta>0\) and large \(m\),
a union bound over at most \(v!\) permutations gives
\[
 \Pr(\Aut\mathcal D\ne G)\le v!\exp(-\eta m^2)=o(1).
\]
Here \(G\) denotes its specified action on \(V\). In particular some
choice of fillings gives exactly this group, as required.
\end{proof}

\begin{corollary}\label{count}
For the orders in Theorem~\ref{main} there are at least
\(\exp(cv^2)\) pairwise nonisomorphic designs with the stated action,
for some \(c>0\) and all sufficiently large \(m\).
\end{corollary}
\begin{proof}
The number of possible labelled fillings at each \(T\) is
\(R=|C|^L/|C^L\cap\operatorname{diag}(\la(H))|\) by
Lemma~\ref{path} and orbit-stabilizer. It is at least
\(|C|^L/h\ge h^{L-1}>1\). They are equiprobable. The labelled design
determines each chosen filling by taking the blocks on \(X_T\) that
meet distinct clusters, since each pair of indices determines \(T\).
Hence at least
\[
 (1-o(1))\,R^{m(m-1)/(L(L-1))}/v!
\]
isomorphism classes have the specified full group. As \(f,h,L\)
are fixed, this is at least \(\exp(cv^2)\) for some \(c>0\).
\end{proof}

\section*{Formal verification}
Theorem~\ref{main}, Lemmas~\ref{dense} and~\ref{seed} and Corollary~\ref{count} are formalized in Lean 4, with the library Mathlib, from one hypothesis. It says that for every block size $j\ge3$, every finite group $P$ and every $\Delta$, the following holds on sufficiently many indices: if each index has at most $\Delta$ partners at which a tag is missing, and the set of remaining tags is an integer combination of labelled $j$-cliques, then that set is a disjoint union of labelled $j$-cliques. The proof of Lemma~\ref{dense} derives this from Theorem~3.1 of~\cite{Kee}. Lean proves neither that theorem nor the derivation. Lemma~\ref{path} is formalized for one $L\ge k$, which is all that Theorem~\ref{main} needs. Lemma~\ref{helpers} is not formalized, because the Lean proofs place the prescribed cliques explicitly. Given the seed, the filling and an outer design, the argument of Section~\ref{sec:rigid} is formalized without using Keevash's theorem. The README of the release repository describes the formal statements.

\section*{Role of AI}
AI assisted the derivations, the formalization, the literature search and the exposition under the author's direction. The Lean kernel checks the formal proofs; process-separated AI reviews compared the formal statements with this paper. Process-separated AI reviews checked the proofs; they are not independent expert peer review, and no independent human expert has examined the proofs. The release repository records the sources, the reviews and their dispositions.

\section*{Release history}
{\sloppy Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/steiner-designs-prescribed-automorphisms}} on January 1, 2027, at 16:44 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25871806}{doi:10.5281/zenodo.25871806}, was registered in the same minute. It contains every result and proof stated here. This copy differs from it only in the title block, this section and one added link in the bibliography.\par}

\end{document}